\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,geometry,hyperref,microtype}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}{Corollary}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\tr}{tr}

\author{requirebuzz}
\date{}
\title{Exact localization with typical eigenvalue counts and arbitrary gap processes}
\begin{document}
\maketitle
\begin{abstract}
For degrees \(d=P+1\) with \(P\equiv1\pmod4\) prime, \(2/3<\beta<1\), and almost every fixed \(0<|E|<1/32\), we construct simple regular graphs of logarithmic girth exhibiting exact localization in windows of width \(N^{-\beta}\). The two-sided nontrivial spectral bound is strictly below \(3\sqrt{d-1}/\sqrt2\). The counts have the Kesten--McKay main term, yet all but a vanishing fraction of the eigenvalues in the window are simple and have eigenvectors supported on a common \(o(N)\)-vertex set. The realizable limits of the normalized consecutive gap processes are precisely the stationary laws on nonnegative sequences with mean at most one. We also prove joint gap/observable realization and a dimension bound for exceptional centers.
\end{abstract}
\section{Statements}
Write \(b=1-\beta\), choose \(0<\sigma<\min(b,\beta-2/3)/100\), set \(\alpha=(\beta+2/3)/2\), and let \(I_N=[E-N^{-\beta}/2,E+N^{-\beta}/2]\). We use the density
\[
 \rho_d(x)=\frac{d\sqrt{4(d-1)-x^2}}{2\pi(d^2-x^2)}
 \quad (|x|<2\sqrt{d-1}).
\]
\begin{theorem}[Targeted spectra]
For almost every such \(E\) and every fixed positive integer \(D\), there is a sequence of sizes \(N\to\infty\) such that any list \(y_1,\dots,y_m\in I_N\), with repeats allowed and \(0\le m\le N^b/2\), can be realized to accuracy \(N^{-D}\) by distinct eigenvalues \(\xi_i\in I_N\) of a simple connected nonbipartite \(d\)-regular graph with \(N\) vertices, girth at least \(c\log N\), and
\[
 \|A|_{\mathbf1^\perp}\|\le (3/\sqrt2-\epsilon_d)\sqrt{d-1}.
\]
There are corresponding unit eigenvectors supported on disjoint sets \(S_i\) of size \(O(N^\sigma\log N)\). The full window dimension \(M_N\) satisfies \(0\le M_N-m=O(N^{b-\sigma})\), uniformly in the list. The graph may depend on the list and the center.
\end{theorem}
\begin{theorem}[Typical counts and stationary gap processes]
For the same parameters, every stationary law on \([0,\infty)^{\mathbb Z}\) with one-coordinate mean at most one occurs as a limit of normalized gap processes, for a sequence with the graph properties above. Uniformly for \(J\subset I_N\),
\[
 M_J=N\rho_d(E)|J|+O(N^{b-\sigma}).
\]
If \(|J|\ge N^{-\beta-\sigma/2}\), this is asymptotic to \(N\int_J\rho_d(x)\,dx\), and \(1-o(1)\) of the eigenvalues counted with multiplicity are simple and supported on a common \(o(N)\)-vertex set \(S\). For \(a=\mathbf1_S-|S|/N\) the mean of \(|\langle v,av\rangle|^2\) over any orthonormal window basis tends to one uniformly in such \(J\). The same holds for one arbitrary unit vector per distinct eigenvalue, or with the normalized eigenspace trace. Consecutive gaps, multiplied by \(N\rho_d(E)\), are periodically extended from the \(M_J-1\) actual gaps; the laws at a uniformly selected starting index converge in finite-dimensional distributions, uniformly in these \(J\), both with and without repeats. Under the corresponding count asymptotic the mean bound is necessary.
\end{theorem}
\section{Weighted paths}
Let \(L_h\) be lower bidiagonal, with diagonal \(1\), subdiagonal \(2\). In the path with \(2h\) positions and alternating weights \(1,2,\ldots,2,1\), assign mass \(1+x\) to the last even position, mass one elsewhere. The smallest positive generalized eigenvalue is \(F_h(x)=1/\|Z_h(x)\|\), where
\[
 (Z_h(x))_{ij}=2^{i-j}\mathbf1_{\{i\ge j\}}
 \begin{cases}\sqrt{1+x}&i=h,\\1&i<h.\end{cases}
\]
Indeed the positive eigenvalues are singular values of \(L_hD_x^{-1/2}\), where \(D_x\) is the even mass matrix; invert and remove alternating signs. Filling the upper triangle by the same geometric entries makes the matrix rank one and changes its norm by at most \(\sum_{k\ge1}2^{-k}=1\). All other positive eigenvalues are therefore at least one. Positivity of the leading eigenvector of \(Z_h^{\mathsf T}Z_h\) gives strict decrease of \(F_h\). Row rescaling gives
\(F_h(x)\sqrt{(1+x)/(1+x')}\le F_h(x')\le F_h(x)\le1\) for \(x'\ge x\ge0\), hence the Lipschitz constant \(1\) suffices.

For \(J_*=[1/2,27/4]\), the interiors of \(F_h(J_*)\), \(h\ge2\), cover \((0,1/32)\). With \(A_h=(4^h-1)/3\), the squared Frobenius norm gives
\[
 \|Z_{h+1}(1/2)\|^2\le (7+1/3)A_h+3/2
 <(31/4)A_h\le\|Z_h(27/4)\|^2.
\]
Both endpoints decrease to zero by taking submatrices, and \(F_2(1/2)>1/32\).

Append pairs with internal weight \(a\in\{1,2\}\), separated by weight \(1\). Schur elimination from the end shows that prepending a pair replaces the current terminal-mass increment \(x\) by
\[
 T_a(x)=\frac{1+x}{a^2-z^2(1+x)}
\]
at spectral argument \(z\); the relevant inverse diagonal entry is \(zT_a(x)\). Denominators below are positive, so the eliminated matrices are invertible. On \([0,9]\) each \(B_e=T_1^e\circ T_2\), \(0\le e\le5\), maps the interval into itself and contracts by \(1/2\) for \(0\le z\le1/32\). Indeed \(T_2(9)<2.51\), each successive \(T_1\) adds at most \(1.1\), and the derivative bound is
\[
 \tfrac14(1-10/4096)^{-2}(1-10/1024)^{-10}<\tfrac12.
\]
The images \(B_e(J_*)\) cover \(J_*\): the first begins below \(1/2\), the last ends above \(27/4\), and consecutive images overlap by \(T_2(27/4)>T_1(T_2(1/2))\).

For positive \(E\) fix \(h\) with \(E\) interior to \(F_h(J_*)\), and write a target \(y=F_h(x)\). At \(z=y\) pull \(x\) back through \(\ell\) of the covering maps, obtaining \(x=B_{e_1}\cdots B_{e_\ell}(v)\), \(v\in J_*\). Append the complementary digits \(5-e_1,\ldots,5-e_\ell\), using zero at the far end. This fixes the number of appended pairs to \(7\ell\), of which \(2\ell\) have weight \(2\), independent of the target. The resulting \(x_{\rm tail}(y)\) differs from \(x\) by at most \(9\,2^{-\ell}\). The function \(z-F_h(x_{\rm tail}(z))\) is continuous and increases at least as fast as \(z\), so its unique root is within that error, also the unique positive eigenvalue in the small interval by the singular-value bound. The negative case is obtained by reflection. Every path eigenvalue is simple by the endpoint recurrence.

Use \(\ell=\lceil(D+8)\log_2n\rceil\) with \(N\sim n\). Clip the targets to distance \(N^{-D-2}\) from the ends and, in increasing order, add \(iN^{-D-4}\). These changes preserve membership and make gaps larger than the subsequent approximation error; this yields distinct in-window values within \(N^{-D}\). A path assigned to a fixed target outside the shrinking window contributes none.
\section{Background and deletion}
Take the nonbipartite Lubotzky--Phillips--Sarnak Cayley graphs on \(\mathrm{PSL}_2(\mathbb F_Q)\) for primes \(Q\equiv1\pmod{4P}\), \(Q>2\sqrt P\). Dirichlet's theorem gives these primes and reciprocity makes \(P\) a square modulo \(Q\). The degree, size \(n=Q(Q^2-1)/2\), logarithmic girth, and Ramanujan bound \(2\sqrt{d-1}\) follow from LPS; see also Alon--Nenadov, Theorem 3.1 (girth at least \(\frac12\log_P n\)) and Liu--Zhou, Example 3.4 (Cayley realization). Pass to at least geometrically growing sizes.

The number \(D_H\) of distinct eigenvalues is \(O(n^{2/3})\). The left regular action commutes with the adjacency operator. A nonconstant eigenspace cannot restrict trivially to the upper unipotent group: its conjugate lower unipotents would also act trivially and together they generate the whole group. A nontrivial additive character appears, and conjugation by diagonal matrices gives its \((Q-1)/2\) distinct square multiples. Thus each nonconstant eigenvalue has multiplicity at least \((Q-1)/2\).

Set \(k=\lfloor n^b\rfloor\), \(a=n^{-\alpha}\). Let \(B\) be the principal matrix after deleting at most \(u\le k n^{2\sigma}\) vertices; let \(C\) be a fixed attachment matrix with \(\|C\|=O_d(1)\), \(\|C\|_F^2=O_d(k n^{2\sigma})\). Fix \(B,C\) before selecting a list. Write \(G_a(E)\) for the inverse of \(B-E\) on spectral distances at least \(a\), extended by zero. For almost every \(E\), eventually
\[
 \#\{|\lambda(B)-E|<a\}=O(k n^{-2\sigma}),\quad
 \#\{j:s_j(G_a(E)C)^2>n^{\alpha+5\sigma}\}=O(k n^{-2\sigma}).
 \tag{4}
\]
The \(a\)-neighborhoods of \(\spec H\) have summable measure; between consecutive distinct eigenvalues of \(H\) there are at most \(u\) eigenvalues of \(B\) by interlacing. Thus away from those neighborhoods the integrated count is at most \(2a uD_H\). Also \(\int\|G_a(E)C\|_F^2\,dE=2\|C\|_F^2/a\). Markov with an \(n^\sigma\) allowance and Borel--Cantelli give (4), since \(\alpha-2/3>50\sigma\). We take a countable intersection over the integer path designs, including \(h,D\). The parameter \(h\) may consequently be selected as a function of \(E\).
\section{Regularization and the two-switch estimate}
Choose \(g=\lfloor c\log n\rfloor\) with \(g(H)>10g\), \((d-1)^{8g}\le n^{\sigma/2}\), and let \(s\) be the least multiple of \(2d\) above \(n^\sigma\). Use \(k\) paths, with spare paths targeting a fixed point outside the window. Replace each position \(i\), of total incident weight \(r_i\in[1,3]\), by \(s\) vertices divided into two labeled halves. Install a connected bipartite \((d-r_i)\)-regular graph of girth at least \(g\) there, subdividing each edge once, and call the resulting midpoints \(T\). Between consecutive positions add as many label-preserving matchings as the weight requests. Each is implemented by unit edges.

Here and below a shortest-cycle switching argument gives the required girth. For a bad shortest cycle of length \(j<g\), exchange one of its eligible edges with an edge whose endpoint set is at distance at least \(g\). There are only \(O_d((d-1)^g)\) forbidden edges. A new cycle with one new edge crosses the old distant sets; one using both either crosses them or uses replacement paths for both removed edges, hence has length at least \(2+2(j-1)>j\), including \(j=2\) for a parallel pair. This decreases the number of shortest cycles. For the within-position bipartite graph use the degree-many matchings and preserve the bipartition in the switch. Disconnected components can then be joined by switches since every edge of a degree-at-least-two regular bipartite graph lies on a cycle (combine its matching with another in the factorization). Between positions repair one matching at a time, with both chosen edges from that same bipartite matching on one label.

The signed normalized constant at each position, zero elsewhere, spans an invariant space \(\mathcal K\) on which \(A\) is the direct sum of the weighted paths. Its values cancel at the midpoints. Write \(J_0\) for the position-to-midpoint matrix. Then \(\ker J_0^{\mathsf T}=\mathcal K|_{S_{\rm all}}\), where \(S_{\rm all}\) comprises all position vertices, and
\[
 \|v\|\le s\|J_0^{\mathsf T}v\|\qquad(v\perp\ker J_0^{\mathsf T}).
 \tag{5}
\]
Conjugate by the labels: one obtains edge differences on connected \(s\)-vertex graphs, and a path of length at most \(s-1\) controls each squared pair difference by \(s\) times the energy. Averaging gives (5).

Give each midpoint \(d-2\) children and each later nonterminal vertex \(d-1\) children, with a fixed depth \(L\). The leaf set \(R\) has size \(r=|T|(d-2)(d-1)^{L-1}\). Delete \(u=r(d-3)/d\) mutually \(6g\)-distant vertices from \(H\); the divisibility follows from \(d\mid s/2\). The deletion is possible by \(u(d-1)^{6g}=o(n)\); the exposed endpoints are distinct and mutually at least \(4g\) apart in the remaining graph \(B\). For neighbors of one deleted vertex use the original girth. Give each leaf exactly \(d-3\) endpoints, each used once; the attachment matrix satisfies \(C^{\mathsf T}C=(d-3)I\). All counts depend on path lengths and total weights only, and \(r,u=O(k n^\sigma\log n)\). Therefore \(B,C\) and \(N=n+O(k n^\sigma\log n)\) are fixed before the targets. Complete the two remaining degrees per leaf with a Hamilton cycle on \(R\). The same repair argument works here, using a two-edge exchange that reverses one arc and preserves a single cycle. Cycles through the background cannot be short by endpoint separation.

Set \(\eta=N^{-\beta}\), \(z=E+i\eta\). Maximize \(|\det(A-zI)|\) over admissible leaf cycles. For two distant oriented edges \((i,i'),(j,j')\), replace them by \(ij,i'j'\); the update is \(UJU^{\mathsf T}\), \(U=[e_i-e_{j'},e_j-e_{i'}]\), \(J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\). Put \(G=(A-zI)^{-1}\) and let \(P_I\) be the window projector. By the determinant lemma and maximality,
\[
 1\ge|\det(J+U^{\mathsf T}GU)|
 \ge\det(U^{\mathsf T}\operatorname{Im}(G)U)
 \ge\frac{\det(U^{\mathsf T}P_IU)}{4\eta^2}.
 \tag{6}
\]
For the middle inequality congruence normalizes the positive imaginary part to identity; each real-part eigenvalue \(x\) has \(|x+i|\ge1\). The last uses \(\operatorname{Im}G\succeq P_I/(2\eta)\). The projected two columns have wedge norm at most \(2\eta\), also after projection to a smaller window subspace.

\section{Counting all window directions}
In \(\operatorname{im}P_I\cap\mathcal K^\perp\) impose the orthogonality conditions on the background and leaf restrictions that remove the two families in (4). Their total codimension is \(O(k n^{-2\sigma})\). For a remaining \(f\), write \(e=(A-E)f\), so \(\|e\|\le\eta\|f\|\); the background equation gives
\[
 \|f_B\|\le n^\alpha\eta\|f\|+
 n^{(\alpha+5\sigma)/2}\|f_R\|.
\]
Starting at the leaves the equations recover each parent from its children, known neighboring entries and residual. The operator copying parents to all children has smallest singular value at least one. Consequently the fixed \(L\) levels, the midpoints, and then \(J_0^{\mathsf T} f_{S_{\rm all}}\) are bounded by \(O_d(\|f_R\|+\|f_B\|+\|e\|)\). Apply (5); the \(s n^\alpha\eta=o(1)\) term is absorbed to obtain
\[
 \|f\|^2\le C_d n^{\alpha+7\sigma}\|f_R\|^2. \tag{8}
\]

Further require \(f_R\) orthogonal to the real Fourier modes on the leaf cycle with \(\min(\cos^2(\pi j/r),\sin^2(\pi j/r))< n^{-6\sigma}\), of total dimension \(O(rn^{-3\sigma}+1)=O(k n^{-\sigma})\). If \(F\) is an orthonormal basis of the surviving \(w\)-dimensional space, set \(X=F_R(F_R^{\mathsf T}F_R)^{-1/2}\), so \(X^{\mathsf T}X=I_w\). The square of the norm of the right factor is \(O_d(n^{\alpha+7\sigma})\) by (8). Write the rows of \(X\) as vectors \(x_i\), and \(m_i=(x_i+x_{i'})/2,\ v_i=(x_i-x_{i'})/2\). The matrices \(M,V\) with these vectors as columns have norm at most one and zero column sums in the sense \(\sum_i m_i=\sum_i v_i=0\). With \(A_+=\|M\|_F^2,\ A_-=\|V\|_F^2\), Fourier diagonalization gives \(A_++A_-=w\) and \(\min(A_+,A_-)\ge n^{-6\sigma}w\).

Put \(W_{ij}=(m_i-m_j)\wedge(v_i+v_j)\). Twice this is the wedge of the two update columns after restriction and orthonormalization. Distant pairs have norm \(O_d(\eta n^{\alpha+7\sigma})\) by (6). There are \(L_0=O_d((d-1)^g)\) nearby partners per edge; for those use
\(\|W_{ij}\|^2\le8\min(\|m_i\|^2+\|m_j\|^2,\|v_i\|^2+\|v_j\|^2)\).
Thus the total square is at most
\(O_d(r^2\eta^2 n^{2\alpha+14\sigma})+16L_0\min(A_+,A_-)\).
For the lower bound put \(C_{ij}=m_i\wedge v_j-m_j\wedge v_i\). Its row and column sums vanish, so it is orthogonal to \(W-C\). The wedge inner-product identity gives
\[
 \begin{split}
 \sum_{ij}\|C_{ij}\|^2
 &=2\big[A_+A_--\tr(MM^{\mathsf T}VV^{\mathsf T})
   -\|MV^{\mathsf T}\|_F^2+(\tr MV^{\mathsf T})^2\big]\\
 &\ge2A_+A_--4\min(A_+,A_-).
 \end{split}
\]
Each negative term is bounded by using one factor's operator norm and the other's Frobenius norm. If \(w\) exceeds a suitable multiple of \(1+L_0\), absorb the smaller energy term and use the Fourier bound. In all cases \(w=O_d(1+L_0+r\eta n^{\alpha+10\sigma})=O(k n^{-\sigma})\), since \(\beta-\alpha>50\sigma\). Restoring the discarded directions counts every unplanted window eigenvalue, including extra multiplicities.

\section{Two-sided spectral edge}
Write \(q=\sqrt{d-1}\), take \(p>q\), and set \(\lambda=p+q^2/p\). Assign ratio \(1/p\) from each leaf into the background trees and onward. In the added trees the ratio from parent to child, calculated from the leaves inward, is
\[
 x_0=(p-2+2/p)^{-1},\qquad x_{j+1}=(\lambda-q^2x_j)^{-1}.
\]
For \(p>1+\sqrt{d-2}\) these ratios decrease to \(1/p\), since \(1/p<x_0<p/q^2\) lie between the fixed points. Give \(S_{\rm all}\) weight \(1\), and give \(T\) weight \(t_L=2/(\lambda-(d-2)x_{L-1})\to2p/(p^2+1)\). The sum of neighboring weights divided by a vertex's own weight is then at most \(\lambda\) except possibly on \(S_{\rm all}\), where it is at most \(3+(d-3)t_L\) once \(t_L<1\). At \(p_*=\sqrt{2(d-1)}\) the margin is
\[
 \lambda-3-(d-3)\frac{2p_*}{p_*^2+1}
 =\frac{(p_*-1)(p_*-2)(p_*-3)}{2(p_*^2+1)}>0.
\]
Choose \(p<p_*\) sufficiently close and then \(L\) sufficiently large; \(\lambda<3q/\sqrt2\).

For any unit \(f\perp\mathbf1\), cut the disjoint background trees attached to the new graph at a pair of successive layers of total squared mass \(O(1/g)\), among their first \(g\) layers. The cut contribution is \(O_d(1/g)\). The absolute Rayleigh form of the inner part is bounded by \(\lambda\) times its squared norm, by summing
\(2|f_x f_y|\le(w_y/w_x)|f_x|^2+(w_x/w_y)|f_y|^2\).
The inner region has \(O_d(k n^{2\sigma}(d-1)^g)=o(n)\) vertices. Extend the outer part by zero to \(H\); its projection onto constants has norm \(o(1)\) by Cauchy--Schwarz and the zero total of \(f\). Its Rayleigh form is at most \(2q\) times its squared norm plus \(o(1)\) in absolute value. This gives the required strict bound, and the bound below \(d\) forces connectedness and nonbipartiteness.
\section{Gap laws, density, and observables}
The mean of the normalized gaps in \(I_N\) is bounded by \(N^b\rho_d(E)/(M_N-1)\to1\). Stationarity passes to limits; apply bounded continuous truncations to the first moment and let the truncation level increase. This proves necessity, also for distinct values if their count has the same asymptotic.

Conversely approximate a stationary process of mean \(\mu\le1\) by finite periodic words of mean exactly one. At each stage choose finitely many bounded Lipschitz cylinder test functions containing the next terms of a countable determining family. Concatenate many independent samples of a long block. The expectation of each interior block statistic is correct by stationarity, boundary proportion is arbitrarily small, and the law of large numbers in the number of blocks controls those statistics and the word's mean simultaneously. If the empirical mean exceeds one, divide the entries by it; their average absolute change is the excess, tending to zero. If below one, add the deficit of the total sum to one entry; any fixed cylinder sees that entry with vanishing frequency. Finally multiply all coordinates by \(1-1/j\) and add \(1/j\) at stage \(j\), to make gaps positive while preserving mean one and convergence. This argument needs no ergodicity.

Choose the stage sufficiently slowly that the period \(p_j\le\log N\). Place points at successive cumulative sums of the periodic gaps up to \(N^b\rho_d(E)\), then divide by \(N\rho_d(E)\) and translate to the left endpoint of the window. Each complete period contains exactly \(p_j\) points in length \(p_j\); all subinterval counts differ from length by \(O(p_j+1)\). In particular \(m=N^b\rho_d(E)+O(\log N)\le N^b/2\) for large \(N\). Apply targeted realization with \(D=4\); in normalized coordinates the errors are \(O(N^{-3})\) and order is preserved. Any count discrepancy from endpoint shifts is \(O(p_j+1)\). The additional \(O(N^{b-\sigma})\) eigenvalues give the stated count error, uniformly. In a subwindow of the asserted size each fixed-length gap statistic of the prescribed points is close to its periodic-word statistic; one extra insertion or repeat removal affects at most a constant number of fixed-length blocks, and the affected fraction is \(O(N^{-\sigma/2})\). Lipschitz test errors from perturbations of prescribed points tend to zero. This proves convergence uniformly.

Each nonsimple prescribed value uses at least one extra dimension. The combined dimension of exceptional eigenspaces, including all unprescribed values, is at most \(2(M_N-m)\). All remaining directions have full mass on \(S=\bigcup_iS_i\), whose size is \(O(k n^\sigma\log n)=o(N)\). This proves the basis-independent claims, including normalized traces and distinct-value averages. A second realization has diagonal entries in \([-1,1]\) and spatial average exactly zero, with the window mean tending to zero and the mean of the squared individual expectations tending to one: put alternating signs on \(S_i\) in order, and balance the sum with signs on its complement (one entry may have intermediate value). The sign masses are each \(N/2+o(N)\); a subinterval of the ordered list has sign sum at most one in absolute value.

\begin{corollary}[Joint gap and observable laws]
For any fixed positive integer \(a\), one can prescribe a stationary law on \(([0,\infty)\times[-1,1]^a)^{\mathbb Z}\) with gap mean at most one. The marks at the left endpoint of each gap are expectations of \(a\) diagonal observables, of norm at most one and spatial mean zero.
\end{corollary}
Sample and approximate marked blocks jointly, correcting only gaps. Put a prescribed mark on each entire supporting set and a constant on its complement balancing the weighted sum, bounded in modulus by \(|S|/(N-|S|)\). Exceptional marks affect a vanishing fraction of every fixed-length block statistic. Necessity follows from the gap argument and the observable norm bounds. The observables are chosen in the construction, not specified in advance.

\section{Exceptional centers and scope}
\begin{theorem}
The exceptional set of centers for the results above has Hausdorff dimension at most \((2/3+22\sigma)/\alpha<1\). If the girth constant and power saving may be chosen rather than fixed in advance, the dimension is at most \(4/(3\beta+2)\).
\end{theorem}
On the grid of mesh \(a=n^{-\alpha}\) the neighborhoods of \(\spec H\) meet \(O(n^{2/3})\) cells. Away from them, the number of cells on which the deletion count can exceed \(k n^{-2\sigma}\) is \(O(n^{2/3+4\sigma})\), since there are at most \(uD_H\) exceptional principal eigenvalues and each enters a bounded number of grid cells. For \(Z(E)=\|G_a(E)C\|_F^2\) the sum of cell suprema is \(O(a^{-2}\|C\|_F^2)\), by the reciprocal-square summability over cell distance from each eigenvalue. The number of cells with \(Z(E)>k n^{\beta-20\sigma}\) somewhere is \(O(n^{2\alpha-\beta+22\sigma})=O(n^{2/3+22\sigma})\). The limsup covering along geometric sizes gives the first dimension bound. Outside it, use singular-value-square cutoff \(n^{\beta-18\sigma}\) in (4); (8) then has exponent \(\beta-16\sigma\), and the counting proof bounds \(w\) by \(O_d(1+L_0+r\eta n^{\beta-13\sigma})\) as required. Countably many designs preserve the dimension bound; a sequence \(\sigma\downarrow0\) gives the second statement.

More generally the proof works with a logarithmic-girth \(d\)-regular background (\(d\ge6\)) whose nontrivial norm stays a fixed amount below \(3\sqrt{d-1}/\sqrt2\) and whose distinct eigenvalue count is \(O(n^\gamma)\) for \(\gamma<\beta\), using \(\alpha=(\beta+\gamma)/2\) and sufficiently small \(\sigma\). The outer Rayleigh estimate then uses that background's norm bound. No existence claim at all degrees follows from LPS alone.

Our count statement is weaker than a vertexwise local law. Indeed if \((P_I)_{xx}\le C M_N/N\) everywhere, then the average mass on \(S\) is \(\tr(\mathbf1_S P_I)/M_N\le C|S|/N\); concentration of window mass on a common \(o(N)\) set is then impossible. This does not rule out every other choice of observables. We construct other graph sequences, not a result about the exact Alon--Ganguly--Srivastava family. Nor do we contradict fixed-window or whole-spectrum quantum ergodicity results: the window shrinks at a polynomial rate.

\noindent AI tools used: ChatGPT
\end{document}